\documentclass[11pt,a4paper,reqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{[<F001BFBFE04B9260D0EB754A89DF8CB7><F001BFBFE04B9260D0EB754A89DF8CB7>]}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,xurl,booktabs}
\usepackage[textwidth=158mm,textheight=233mm,headheight=14pt,headsep=16pt]{geometry}
\definecolor{ink}{HTML}{144866}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfauthor={Ke Yu},
pdftitle={Three-point bounds fail for Kerdock spherical codes}]{hyperref}
\usepackage{bookmark}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathsf T}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\B}{\mathcal B}
\newcommand{\A}{\mathcal A}

\newcommand{\Gm}{\mathcal G}
\newcommand{\sym}{\operatorname{Sym}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\doiurl}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\DeclareMathOperator{\diag}{diag}
\title[Three-point bounds for Kerdock codes]{Three-point bounds fail for Kerdock spherical codes}
\author{Ke Yu}
\thanks{Preprint, version 1.0-rc1. ORCID \href{https://orcid.org/0009-0005-8320-6534}{0009-0005-8320-6534}.}
\date{}
\begin{document}
\begin{abstract}
We disprove the spherical assertion of Conjecture~1.4 of Cohn,
de Laat and Leijenhorst on the power of three-point bounds.
In dimension $d=4^{64}$ we construct a distribution on angles
that passes every degree of the Bachoc--Vallentin program at
size $d(d+3)$ and maximum inner product $(1-1/(4d))/\sqrt d$.
A Kerdock spherical code has only $d(d+2)$ points and maximum
inner product $1/\sqrt d$. The obstruction concerns the bound
and is consistent with the geometric optimality of the code.
For all sufficiently large integer dimensions, the infimum of
the three-point bounds at $1/\sqrt d$ exceeds $d(d+2)$ by
$\Theta(d^{5/4})$. This estimate also holds for the reduced
program. We obtain the lower bound by mixing two triangle laws
with shared edge values, and the upper bound by implementing
Pfender's inequality in the reduced program. We also determine
the order of the correction to the separation threshold for
sizes from $d(d+2)$ to $2d^2$.
\end{abstract}

\maketitle
\section{Introduction}

For a finite set of unit vectors in $\R^d$, the largest inner product
between distinct members determines the minimum distance.
Let $\A(d,s)$ be the largest possible cardinality when all these
inner products are at most $s$. We shall study upper bounds for
$\A(d,s)$ near
\[
                 e=d^{-1/2},\qquad n_0=d(d+2),\qquad y=d^{-1/4},\qquad r=1/d.
\]
One reason for the importance of this point is the existence of
complete families of real mutually unbiased bases in dimensions
$d=4^j$. There are $d/2+1$ bases in such a family, and vectors
from different bases have inner product $\pm e$. Taking both signs
of every vector gives $n_0$ points. The classical examples are the
Kerdock spherical codes \cite{CKM,CDL}.

Cohn, de Laat and Leijenhorst \cite[pp.~7--8 and Table~3.1]{CDL}
proved optimality in dimensions $16,64,256,1024$ by exact three-point
bounds, of degrees $8,9,10,18$, respectively. They conjectured
that three-point bounds would prove optimality for every $j\ge2$.
Cheng \cite[Corollary~1.3]{Cheng} settled the remaining geometric
cases $d=4^j\ge4096$. Together these results give $\A(d,e)=n_0$
in the classical family for $j\ge2$. The question about the power
of three-point bounds remains distinct. As the authors of \cite{CDL}
observed, an increase in the required degrees might foreshadow a
failure of the method.

\subsection{The packing gap}

Let $\B_3(d,s)$ be the infimum over all finite degrees of the
three-point upper bounds in \cite[(3.1)]{CDL}. We specify the
normalization in Section~\ref{sec:program}. The following statements
hold also for the original Bachoc--Vallentin bound \cite{BV}.

\begin{theorem}\label{th:gap}
For all sufficiently large integer $d$,
\begin{equation}\label{eq:main}
       d^2+2^{-30}d^{5/4}
       \ \le\ \B_3(d,d^{-1/2})\
       \le\ d(d+2)(1+d^{-3/4}).
\end{equation}
In particular
$\B_3(d,d^{-1/2})-d(d+2)=\Theta(d^{5/4})$.
There is also the following explicit bound at a smaller inner product:
\[
 \B_3\left(d,\frac{1-1/(4d)}{\sqrt d}\right)\ \ge\ d(d+3),
                                  \qquad d=4^{64}.
\]
\end{theorem}

The spherical assertion of \cite[Conjecture~1.4]{CDL} therefore
fails at $j=64$. In the explicit example
the upper bound on cardinality stays at least $d$ above the Kerdock
size on an entire interval to the left of $e$, even after rounding
down to an integer. The same distribution implies feasibility at
the Kerdock size in a fixed-cardinality formulation.
The examples are distributions on angles. There is no claim of a
competing spherical code, or any consequence against the optimality
of the associated binary codes. The question about universal
\emph{energy} optimality in \cite[\S1.4]{CDL} is separate. The companion
paper \cite{YuEnergy} studies that question for potentials with
large logarithmic derivative. Neither main theorem uses the
other. The self-contained proof packages share auxiliary
results on actual configurations.

For the explicit counterexample, one can go directly from
Section~\ref{sec:program} to the tables in
Section~\ref{sec:construction}, the estimate \eqref{eq:laplace}
and the exact checks in Section~\ref{sec:example}. Neither the
asymptotic expansions nor the inverse estimate is needed.
The two files \texttt{witness.json} and \texttt{witness.py}
in the supplement suffice to check the finite certificate directly
(Appendix~\ref{sec:replay}).

\subsection{A uniform inverse estimate}

For real $N\ge2$ put
\[
  s_3(d,N)=\inf\{s\in[-1,1):\B_3(d,s)\ge N\}.
\]
This is the threshold at which the bound ceases to exclude $N$
points. Define $s_0=e-e^3$. We use $k$ in the next statement for
a cardinality increment.
\begin{theorem}\label{th:window}
Uniformly for real $0\le k\le d^2-2d$ as $d\to\infty$,
\begin{equation}\label{eq:window}
 (1-o(1))\frac{d+k}{1+k/d^2}\,d^{-11/4}
 \ \le\ s_3(d,n_0+k)-s_0
 \ \le\ 2^{30}(2d+k)d^{-11/4}.
\end{equation}
The left inequality holds throughout $0\le k\le C d^2$ for every
fixed $C>0$, with the error allowed to depend on $C$.
\end{theorem}
In particular
\[
             s_3(d,n_0)=d^{-1/2}-d^{-3/2}+\Theta(d^{-7/4}).
\]
The leading correction has coefficient one. The next term costs an
additional factor $d^{-1/4}$. The right side of \eqref{eq:window}
comes from a feasible fixed-cardinality angular law in every
sufficiently large dimension. There are no restrictions on $d$
from the existence of actual bases.

\subsection{How the two estimates work}

The upper bound on cardinality combines a quartic with Pfender's
control on the sum of $t^2-s$ over contacts $t<-\sqrt s$
\cite[Theorem~4.3]{Pf}. Applied to actual codes, this is an
instance of Pfender's method. It can also be recovered using the
local maximum in Musin's extension \cite[Theorem~1]{Musin}.
The issue here is that a feasible distribution on triples need not
come from realizable neighbourhoods. In
Section~\ref{sec:upper} we give a direct conversion to the
three-point cone, even in the formulation that omits the separate
two-point variables. For related reductions to constraints on
distance distributions see \cite[Theorem~2.1]{MusinDD}.

The lower bound on the program value is the more delicate direction.
One would like to put nearly all off-diagonal mass on a single pair
of values $\pm a$ and include a partner at $-1$ for each point.
The transverse third harmonic detects a defect in this prescription.
We mix it with a second law in which a point has no prescribed
partner. This law permits three extra negative inner products.
Its rarest value is of order $-d^{-1/4}$, the scale that also occurs
in the Pfender constraint. A radial test takes the same values
on $\pm a$ in both laws. This allows the two contributions to
compensate one another. We prove positivity in the first four
nonconstant harmonics by a calculation with matrices of order five.
One estimate handles every higher harmonic.

For perspective, the degree-five comparison in
\cite[\S1.3]{Cheng} gives the value below. We show that allowing
all degrees leaves the ordinary two-point bound at $s=e$ equal to
$d^2+\tfrac12d^{3/2}+\tfrac32d$ for large $d$.
Appendix~\ref{sec:two} includes a proof using the degree-five
Levenshtein quadrature and the higher-degree test of
\cite{BDHSS,BDHSS2}. Thus the three-point method changes the power
of the error in the cardinality bound. Section~\ref{sec:local}
examines the extent to which the triple distributions can be
extended to larger sets of labels.

\section{Three-point programs}\label{sec:program}

Write $P_j^{(d)}$ for the spherical zonal polynomial of degree $j$
in ambient dimension $d$, normalized to take the value one at one.
Throughout $d\ge4$ and $-1\le s<1$. For three unit vectors let
\[
     t=x\cdot y_1,\qquad u=x\cdot y_2,\qquad v=y_1\cdot y_2 .
\]
The anchor is $x$. The Gram domain is given by
\[
        -1\le t,u,v\le1,\qquad 1+2tuv-t^2-u^2-v^2\ge0.
\]
Let $\Gm_s$ denote its intersection with $[-1,s]^3$.
With $U=(1-t^2)(1-u^2)$ and $b=v-tu$, put
\begin{equation}\label{eq:kernel}
        H_j(t,u,v)=U^{j/2}P_j^{(d-1)}(b/\sqrt U).
\end{equation}
By parity this is a polynomial. At a pole of either incident edge
it vanishes for $j>0$ by the Gram condition. Also $H_0=1$.

\subsection{Bounds and witnesses}
Let $\sym$ average over all six permutations of $t,u,v$.
In the notation of \cite[(3.1)]{CDL}, $\B_3(d,s)$ is the infimum of
$1+F(1,1,1)$ over finite sums $F$ of terms
\begin{equation}\label{eq:ray}
        \sym\big[g(t)g(u)H_j(t,u,v)\big],
                       \qquad j\ge0,\qquad g\in\R[t],
\end{equation}
satisfying
\begin{equation}\label{eq:constraints}
  3F(t,t,1)\le-1 \quad(-1\le t\le s),\qquad
  F(t,u,v)\le0 \quad((t,u,v)\in\Gm_s).
\end{equation}
Indeed a positive semidefinite matrix in the monomial basis of
degree at most $\ell-j$ decomposes as a sum of outer products.
This gives \eqref{eq:ray} at truncation $\ell$, and conversely.
Only order zero contributes to $F(1,1,1)$. Consequently
$F(1,1,1)$ is the sum of the entries of the order-zero matrix,
as in the objective of \cite[(3.1)]{CDL}.

For real $N\ge2$, a \emph{law of size $N$ at $s$} consists of nonnegative measures
$\Pi,\Lambda$ of respective masses $N^2,N^3$. We use only finitely
many atoms. The following are the conditions.
\begin{enumerate}
\item The support of $\Pi$ is in $[-1,s]\cup\{1\}$, with
$\Pi\{1\}=N$. The symmetric measure $\Lambda$ is on the Gram
domain with each edge marginal $N\Pi$.
\item On the face $v=1$ the measure is the image of $\Pi$ under
$t\mapsto(t,t,1)$. The other faces follow by symmetry.
\item For every $j\ge0$ and every polynomial $g$,
\begin{equation}\label{eq:PSD}
            \int g(t)g(u) H_j(t,u,v)\,\dd\Lambda\ge0.
\end{equation}
\end{enumerate}
On finite support every radial array can be interpolated.
The interpretation for an actual code uses all ordered pairs and
triples, including repetitions. In \eqref{eq:PSD} each anchor
then contributes a squared norm by the addition formula.

\begin{lemma}\label{lem:bridge}
A law of size $N$ at $s$ forces $\B_3(d,s)\ge N$.
It gives the same lower bound for the full Bachoc--Vallentin
program.
\end{lemma}
\begin{proof}
Integrating the certificate gives
\[
 0\le N^{-1}\int F\,\dd\Lambda\le F(1,1,1)-(N-1).
\]
In fact the corner has mass $N$, there are three faces of mass
$N(N-1)$ after removing the corner, and the remaining part lies
in $\Gm_s$. This argument applies to every degree at once.

For the other assertion we spell out the extra checks in
\cite[\S4]{BV}. The tests imply
\begin{equation}\label{eq:lp}
               \int P_j^{(d)}(t)\,\dd\Pi\ge0 .
\end{equation}
Indeed $P_j^{(d)}(v)$ is a positive sum of unsymmetrized kernels
as in \eqref{eq:ray} by the addition formula relative to the
anchor \cite[Proposition~3.6]{BV}. To see the positivity directly,
take an orthonormal basis of real degree-$j$ harmonics. Expand
each basis vector on the latitudes about $x$ in harmonics of
$x^\perp$. The coefficients at degree $i$ are
$(1-t^2)^{i/2}$ times polynomials in $t$, by harmonic decomposition
of the polynomial in its transverse coordinates. Averaging a
product of the same basis vector at $y_1,y_2$ over rotations
fixing $x$ gives the required positive sum by orthogonality.
Sum over the basis, integrate and use the marginal on $v$.
The edge marginal condition is essential to this deduction
from the matrix tests, as noted in \cite[Remark~4.1]{BV}.

Sort the three arguments of $\Lambda/N$ and remove the fixed
corner. Denote the resulting measure by $X$. The mass on the
sorted repeated face $D_0$ is $3(N-1)$ and the remaining mass on
the sorted distinct domain $D$ is $(N-1)(N-2)$. In particular
\[
 \begin{pmatrix}
      1 & X(D_0)/3\\
      X(D_0)/3 & X(D_0)/3+X(D)
 \end{pmatrix}
 =\binom{1}{N-1}\binom{1}{N-1}^{\!\T}.
\]
The linear programming tests on $D_0$ are precisely
\eqref{eq:lp} multiplied by $3/N$, including their constant
corner contribution. The other matrix tests are \eqref{eq:PSD}
with the symmetrized kernels. Sorting already counts orbit
multiplicities, also when some angles coincide. This verifies the
full primal at every degree, and its objective is $1+X(D_0)/3=N$.
\end{proof}

The reverse estimates in this paper use only
\eqref{eq:ray}--\eqref{eq:constraints}. Any such certificate is
permitted in the full program by setting its additional dual
variables to zero. Equivalently, at any level containing the
certificate, its integral against the primal variables is
nonnegative by the matrix tests. The mixed and distinct signs then
give $0\le F(1,1,1)-X(D_0)/3$. In particular, taking the infimum
of the primal suprema over levels gives a value at most $\B_3(d,s)$.
This argument works for both atomic and general finite Borel
measures. Our lower bounds use atomic measures, so no equality of
these two suprema or strong duality is needed.

\subsection{Decreasing the size}

\begin{lemma}\label{lem:thin}
A law of size $N>2$ gives one of every size $N'$ with
$2\le N'\le N$ at the same inner product bound.
\end{lemma}
\begin{proof}
Normalize the off-diagonal measure to a probability $\nu$ and
the distinct part of the triple measure to a probability $\xi$.
The marginals of $\xi$ are $\nu$ by the face conditions. Keep
these two probabilities and restore the three faces and the
corner using the new size.
For $j>0$ the form divided by $N(N-1)$ is
\[
 \int g(t)^2(1-t^2)^j\,\dd\nu(t)
        +(N-2)\int g(t)g(u)H_j(t,u,v)\,\dd\xi .
\]
For $j=0$, first minimize over $g(1)$, which may be chosen
independently. This subtracts $(N-1)(\int g\,\dd\nu)^2$ from
the analogous expression. Both forms are affine in $N$ and
are nonnegative at 2, in the second case by the variance
inequality. The assertion follows.
\end{proof}

\section{A quartic upper bound within the three-point program}
\label{sec:upper}

\subsection{The cost of large negative inner products}
Fix $0<s<1$, let $D=1-s$, and on the compact set
$[-1,s]\cup\{1\}$ put
\[
   G(t)=
   \begin{cases}
      t^2-s,&t<-\sqrt s,\\
      0,&t\ge-\sqrt s ,
   \end{cases}
   \qquad
   g(t)=\sqrt{G(t)},\qquad \chi(t)=\one_{\{1\}}(t).
\]
All three functions are continuous on this set.
For an actual code the sum of $G$ in each row is at most $D$.
This is precisely the function in Pfender's theorem
\cite[Definition~4.1 and Theorem~4.3]{Pf}, written there as
$\chi-G/D$ on the allowed inner products.

For a law of size $N$ one obtains $\int G\,\dd\Pi\le ND$
from the two lowest projected orders. Indeed on the admissible
triples one has
\begin{equation}\label{eq:g}
 g(t)g(u)(v-tu)\ \le\ D\chi(v)G(t)-G(t)G(u).
\end{equation}
When $v=1$ this is equality since $u=t$. Otherwise, if both
factors on the left are positive, $tu-s\ge g(t)g(u)$ by
squaring. Integrate and use order one on the left. Order zero
with $G$ and the constant test gives
\[
 \frac1N\left(\int G\,\dd\Pi\right)^2
 \ \le\ \int G(t)G(u)\,\dd\Lambda
 \ \le\ D\int G\,\dd\Pi .
\]
It is useful to have the same argument in certificate form, since
the program in \cite{CDL} has fewer variables than the original
one and we impose exact marginal conditions on our witnesses.

\begin{proposition}\label{prop:conversion}
Suppose a polynomial $P$ has constant spherical coefficient
$h>0$ in dimension $d$ and nonnegative other spherical
coefficients. Suppose also that $P(t)\le L G(t)$ on $[-1,s]$,
where $L>0$. Then
\begin{equation}\label{eq:transfer}
               \B_3(d,s)\le Z:=\frac{P(1)+L(1-s)}h .
\end{equation}
\end{proposition}
\begin{proof}
Set
\[
       b=D/2,\qquad w=LZ/D,\qquad
       \gamma=hZ^2-wb^2=Z(P(1)+3LD/4)>0 .
\]
For a function $f$ write $f^{\otimes2}=f(t)f(u)$. Consider
\begin{align*}
 \Phi=\sym\Big[&P(v)-h+w g^{\otimes2}(v-tu)\\
               &+w\big(G-b(\chi+1/Z)\big)^{\otimes2}
                      +\gamma(\chi-1/Z)^{\otimes2}\Big].
\end{align*}
The first term belongs to the cone of Section~\ref{sec:program}
by the addition formula used in Lemma~\ref{lem:bridge}.
The others have orders one and zero, with continuous radial
functions for now. Use $P(v)\le P(1)\chi(v)+L G(v)$
and \eqref{eq:g}. The cross terms involving $\chi$ and $G$
cancel under symmetrization because $2b=D$. The terms linear
in $G$ cancel by $2wb/Z=L$, and the constant term vanishes by
$wb^2+\gamma=hZ^2$. The result is
\[
             \Phi\le hZ\,\sym\big[Z\chi(t)\chi(u)-\chi(v)\big],
\]
with equality at the corner. Dividing by $hZ$ gives the two
inequalities in \eqref{eq:constraints} and value $Z-1$ at the
corner.

For a finite polynomial certificate, choose $\bar h=h-\epsilon>0$
and use $\bar h$ in the definitions of $Z,w,\gamma$ and the
divisor, keeping the actual term $P(v)-h$ unchanged. The constant
residual before division is now $-\epsilon$. This gives strict
uniform slack in both inequalities. Approximate the three radial
functions uniformly on $[-1,s]\cup\{1\}$ by polynomials, retaining
the displayed squares. With sufficiently accurate approximation
the constraints hold and the objective tends to $Z$ as
$\epsilon\downarrow0$. This proves the infimum bound.
\end{proof}

The same argument allows the sum-of-squares formulation following
\cite[(3.2)]{CDL} with unbounded degrees. For
$p(t)=(1+t)(s-t)$,
\[
              2p(t)+(t+1-s)^2=1+s^2-t^2 .
\]
The sum of the three copies of $p$ is one of the symmetric
generators in that formulation. Thus both quadratic modules are
Archimedean. Apply Putinar's theorem \cite{Putinar} to the two
strict polynomial inequalities and average the trivariate
multipliers over permutations. No bound on the degree for this
last step is needed.

\subsection{The polynomial and its range}
Put $y=d^{-1/4}$, so $e=y^2$, and put $r=1/d$. The following
upper bound also applies to actual codes by Pfender's theorem alone.

\begin{proposition}\label{prop:quartic}
Fix $0<\eta<1$. Uniformly on
$s_0\le s\le s_0+\eta y^3$ for all sufficiently large $d$,
\begin{equation}\label{eq:explicit}
 \B_3(d,s)\le
 Z(s)=\frac{(1+r)(1-s\sqrt s)+2e(\sqrt s-s)}
              {r\big[(1-r)/(d+2)+(e-s)(e+\sqrt s)\big]} .
\end{equation}
\end{proposition}
\begin{proof}
Take
\[
 P(t)=(t+e)^2(t-s)(t+\sqrt s),\qquad
 L=(1-e)^2\,\frac{1+s}{1+\sqrt s}.
\]
On $[-\sqrt s,s]$ we have $P\le0$.
For $z=-t>\sqrt s>e$, the ratio
\[
                \frac{P(-z)}{G(-z)}
                   =(z-e)^2\,\frac{z+s}{z+\sqrt s}
\]
increases to $L$ at $z=1$. The two factors are separately increasing.

Write $P(t)=t^4+c_3t^3+c_2t^2+c_1t-rs\sqrt s$. Then
\[
 \begin{split}
 c_3&=2e+\sqrt s-s,\qquad
 c_2=r+2e(\sqrt s-s)-s\sqrt s,\\
 c_1&=r(\sqrt s-s)-2es\sqrt s .
 \end{split}
\]
In the monic zonal basis the nonconstant coefficients, in
descending order, are
\[
 1,\qquad c_3=y+O(y^2),\qquad
 c_2+\frac6{d+4}=y^3+O(y^4),\qquad
 c_1+\frac{3c_3}{d+2}=2y^5+O(y^6).
\]
The constant term, computed from the second and fourth spherical
moments, is
\[
 h=2r\left[\frac{1-r}{d+2}+(e-s)(e+\sqrt s)\right].
\]
It satisfies $h/(2y^8)=1-(s-s_0)/y^3+O(y)$, so is positive in
the stated range. Finally $P(1)+L(1-s)$ is twice the numerator of
\eqref{eq:explicit}. Apply Proposition~\ref{prop:conversion}.
\end{proof}

At $s=e$, \eqref{eq:explicit} gives exactly $n_0(1+y^3)$,
proving the upper estimate in Theorem~\ref{th:gap}. For comparison,
at $s=e+K y^3$ with $0<K<1$ fixed, the bound is
$(1+o(1))d^2/(1-K)$. Appendix~\ref{sec:two} shows that the
ordinary two-point bound divided by $d^2$ diverges in this regime.

\begin{proof}[Proof of the lower estimate in Theorem~\ref{th:window}]
Let $J=P(1)+L(1-s)$, so $1/Z=h/J$. At $s_0=e-e^3$,
\[
 h=2y^8(1+y^3-2y^4+O(y^6)),\qquad
 J=2(1+y^3-y^4+O(y^6)).
\]
In particular $Z(s_0)=d^2+d+o(d)$. Over the interval in
Proposition~\ref{prop:quartic}, differentiation gives
\[
 h'=-2y^5(1+O(y)),\quad J'=O(y),\quad
                 -(1/Z)'=y^5(1+O(y)).
\]
Given fixed $C>0$, choose $\eta<1$ with $1/(1-\eta)>1+C$.
For every $N=n_0+k$ in the stated range there is then a unique
$s_*$ in the interval with $Z(s_*)=N$. By monotonicity of the
program in $s$ and the upper bound on $[s_0,s_*)$,
$s_3(d,N)\ge s_*$. The mean value theorem gives, uniformly,
\[
 s_*-s_0=(1+o(1))y^{-5}
             \frac{d+k+o(d)}{Z(s_0)N}
         =(1+o(1))\,\frac{d+k}{1+k/d^2}\,d^{-11/4}.
\]
\end{proof}

\section{Two distributions with common edge values}
\label{sec:construction}

We now prove the obstruction. The parameters are
\begin{equation}\label{eq:params}
 y=d^{-1/4},\quad e=y^2,\quad r=y^4,\quad
 N=d^2(1+\rho),\qquad a=e(1-r+2^{30}\rho y).
\end{equation}

\begin{theorem}\label{th:family}
For all sufficiently large $d$ and all $2r\le\rho\le1$,
there is a law of size $N$
at $a$ as in Section~\ref{sec:program}. There are five nonpolar edge
values, all of which occur. At $\rho=1$ the pole $-1$ is absent.
\end{theorem}

The limits below are uniform for $2r\le\rho\le1$ as $y\to0$.
We first describe the two states of the construction. The second
state is taken with probability $\rho$, the first with probability
$1-\rho$. Both use the same size $N$. Repeated labels always copy
the same vector. Only edge and triangle distributions have to be
specified.

\subsection{The paired state}

Think of $N/2$ lines, with both orientations present on each.
Opposite orientations on a line have product $-1$. A pair of
labels on different lines has product $\pm a$ with fair signs.
On three different lines give the three signs the joint law
\begin{equation}\label{eq:pairedsign}
           \Prb(\sigma,\eta,\zeta)
                  =\frac{1+a\sigma\eta\zeta}{8}.
\end{equation}
This law is invariant under reversing a line, which changes two
signs. Use the induced signs when a line recurs in a triangle.

For clarity the following are the actual masses, also for
nonintegral $N/2$. Include the corner with mass $N$ and each
placement of $(1,-1,-1)$ with mass $N$. For each placement of
the exceptional coordinate, use
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Edge values & Mass for each $\sigma\in\{-1,1\}$\\
\midrule
$(1,\sigma a,\sigma a)$ & $N(N-2)/2$\\
$(-1,\sigma a,-\sigma a)$ & $N(N-2)/2$\\
\bottomrule
\end{tabular}
\end{center}
On the rest use \eqref{eq:pairedsign} with mass $N(N-2)(N-4)$.
The pair law has masses $N,N,N(N-2)/2,N(N-2)/2$ at
$1,-1,a,-a$, respectively.
The table has the required one-edge marginals and repeated faces
by summation.

\subsection{The state without partners}

Here every distinct pair has product $aV$. There are five possible
values for $V$, in the indicated order:
\begin{equation}\label{eq:alphabet}
               1,\quad -1,\quad -1/2,\quad -2,\quad -A,
                     \qquad A=\frac1{2y}.
\end{equation}
The last three values are called exceptional, with respective
indicators $L,B,R$. Write
\[
      f=64y,\quad g=y,\quad w=128y^4,\quad D=y^3/16 .
\]
The exceptional probabilities are $f,g,w$ and $\E V=y/2$.
These data determine the two ordinary probabilities, each
$1/2+O(y)$. Use the resulting pair distribution with mass
$N(N-1)$ and add the diagonal of mass $N$.

On the edges of a distinct triangle take the following exchangeable
law. In the table, a word denotes the expectation of a product
with its letters on \emph{different} edges. For example $VVL$
means $\E[V_1V_2 L_3]$. Letters may be permuted.
\begin{equation}\label{eq:moments}
\begin{array}{lll}
 VV=f^2, & LL=2f^2, & BB=2g^2,\\
 RR=8w^2, & LB=fg, &\\
 LR=\dfrac{3f^2/4-6fg}{A^3-A},&
 BR=\dfrac{3fg/8-12g^2}{A^3-A},&\\[5pt]
 VVV=2y^2, & VVL=-64y^3,& VVR=-yw/2,\\
 VLL=D, & VBB=D, & VRR=4w^2,\\
 LLB=D, & LBB=D/4, & BBB=D,\\
 RRR=w^3/y^2. &&
\end{array}
\end{equation}
All unlisted mixed moments of length two or three are zero.
Since
\[
                         F=(1,V,L,B,R)^\T
\]
is a basis of functions on the five values, we have specified
a unique signed law. It has the given marginals. Use it with
mass $N(N-1)(N-2)$, and complete the three faces and the corner
as required. In both states all triangles on distinct lines
or distinct unpaired labels have Gram matrix tending to the
identity, since $aA=O(y)$. All other triangles satisfy the
Gram condition by copying or reversing a vector.

\subsection{Some design choices}

A large negative value is efficient at changing the fourth
moment. Here $w A^4=8$, while $w A^3=16y$ tends to zero. Its
effect on the odd moments still matters. The value $-1/2$
contributes positively to $V^3-V$, and we can balance this
against the other two exceptional values. More precisely,
\[
                V^3-V=\tfrac38 L-6B-(A^3-A)R .
\]
The formulas for $LR,BR$ make the expectation of the right side
on one edge times $L$ or $B$ on a second edge zero. This removes
two potentially costly entries in the third projected harmonic.
A second cancellation, in the first harmonic, comes from
$VVR=-yw/2$. It reflects the projection term $-tu$ in
\eqref{eq:kernel}. The small three-letter probabilities on $L,B$
supply positive diagonal entries at order two.

\section{Probabilities and the extreme harmonic orders}
\label{sec:positive}

\subsection{The probability checks}
Let $p_i,p_{ij},p_{ijk}$ denote the one-, two- and three-edge
probabilities for \eqref{eq:alphabet}--\eqref{eq:moments}
on distinct labels. Indices name outcomes, so the last three
indices may equally well be written $L,B,R$.
For $\sigma=\pm1$ the ordinary outcome indicator is
\begin{equation}\label{eq:invert}
 I_\sigma=\tfrac12\big[1+\sigma V+(\sigma/2-1)L
                    +(2\sigma-1)B+(\sigma A-1)R\big].
\end{equation}

\begin{lemma}\label{lem:prob}
For all sufficiently small $y>0$ the distinct triangle law is
nonnegative. In addition, uniformly over its five outcomes,
\[
          p_{iR}/p_i=O(w).
\]
Conditional on one specified exceptional outcome, the four
probabilities of two ordinary outcomes are $1/4+O(y)$ each.
The eight ordinary triple probabilities are $1/8+O(y)$ each.
\end{lemma}
\begin{proof}
The exceptional pair probabilities are comparable to the products
of their marginals. In particular
\[
        \frac{p_{LR}}{fw}\longrightarrow\frac{21}8,\qquad
        \frac{p_{BR}}{gw}\longrightarrow\frac34 .
\]
The exceptional triple probabilities in \eqref{eq:moments}
are nonnegative and $o(1)$ relative to each corresponding pair
probability. With two exceptions fixed, the conditional mean of
$V$ on the third edge tends to zero, except for $RR$, where
it is $1/2$. Removing the third exceptional outcomes changes
these moments by $o(1)$, even for $RR$, since $Aw/y^2=O(y)$.
Thus both possible ordinary signs in the remaining slot have
positive mass.

Now condition on just one specified exceptional event. The two
remaining first moments of $V$ are zero and their product moment
is $-y^2,0,-y/2$, respectively, for $L,B,R$. Removing events with
any further exception changes the mass and these three moments
by at most
\[
                  O(f+g+Aw+A^2w^2/y^2)=O(y).
\]
Indeed a single further $R$ costs at most $O(Aw)$ and two
further copies can occur only in $RRR$. Inverting the two
ordinary signs gives the four asserted estimates. Finally,
in the unconditional moments with at most one factor of $V$
per slot, all exceptional events together cost
$O(f+g+Aw)=O(y)$ by the same conditioning. The remaining
eight masses are therefore $1/8+O(y)$ by ordinary sign inversion.
The bound on $p_{iR}/p_i$ follows from the exceptional ratios
and from $p_i\to1/2$ at the two ordinary outcomes.
\end{proof}

\subsection{Order zero}
In the paired state, at each anchor the two satellite tests on
an outside line add to the constant $g(a)+g(-a)$. Including the
anchor and its partner, \eqref{eq:PSD} at order zero is precisely
\[
 N\left[g(1)+g(-1)+\tfrac{N-2}2\big(g(a)+g(-a)\big)\right]^2.
\]
This follows from the mass table for any real $N$ under consideration.

For the other state it suffices that two different satellites
at a fixed anchor have nonnegative covariance for every common
test. In fact the order-zero form divided by $N$ is the square
of the total mean, plus $N-1$ times the single-satellite variance
and $(N-1)(N-2)$ times this covariance.
Use the variables $(V/f,L/f,B/g,R/w)$, with $f,g,w$ as in the
moment table. Their cross-covariance matrix on two different edges
is symmetric and tends to
\[
 \begin{pmatrix}
 1-1/128^2&-1/128&-1/128&-1/128\\
 -1/128&1&0&13/8\\
 -1/128&0&1&-1/4\\
 -1/128&13/8&-1/4&7
 \end{pmatrix}.
\]
Eliminating the two middle unit diagonals leaves positive
diagonals greater than $0.99$ and $4$, with cross entry of
absolute value below $0.01$. This proves the claim since the
four variables and the constant span all tests.

\subsection{All orders from five onwards}
We use the following elementary uniform estimate. If $j\ge h$,
where $h$ is a fixed positive integer, then
\begin{equation}\label{eq:laplace}
 |P_j^{(m)}(z)|
 \le\E\big(z^2+(1-z^2)Y^2\big)^{h/2}
 \le C_h\big(|z|^h+m^{-h/2}\big).
\end{equation}
Here $Y$ is one coordinate of a uniform unit vector in
$\R^{m-1}$. Indeed average the harmonic polynomial
$(x\cdot(p+\mathrm i q))^j$ over unit $q\perp p$, where $p$
is a fixed unit vector. The coefficient vector has bilinear
square zero, and the rotational average is zonal and takes the
value one at $p$. With $z=x\cdot p$ the modulus of the linear
factor is at most one, giving the first inequality. The second
follows from the spherical moments.

Fix $j\ge5$. Absorb the two factors $(1-t^2)^{j/2}$ and
$(1-u^2)^{j/2}$ into the tests, discarding the poles where the
kernel vanishes. For the unpaired state, conditional on one
incident value, the opposite product has magnitude $O(e)$ except
with probability $O(w)$, when it has magnitude $O(y)$.
Both incident products are $O(y)$. Thus the projected cosine
is $O(|v|+e)$. By \eqref{eq:laplace} with $h=5$ the conditional
expected absolute kernel on distinct triangles is
\[
                     O(e^5+wy^5)=O(y^9).
\]
Integrating $2|g(t)g(u)|\le g(t)^2+g(u)^2$ shows that the possible
negative contribution relative to the repeated satellite is at
most $(N-2)O(y^9)=O(y)$. It is essential here to condition on
just one incident edge.

For the paired state combine the two tests on each outside line
as $g(a)+(-1)^j g(-a)$. The repeated line contributes the square
of this expression. On different lines the projected cosine is
$O(e)$, and sign reversal reduces the test to the same combination
by parity. The relative cost is at most $(N/2-2)O(e^5)=o(1)$.
Equivalently these conclusions follow from the paired coefficient
in \eqref{eq:pairedblock} below after absorbing the latitude
factors. This proves all the remaining high-order inequalities
in each state separately.

\section{The four remaining matrices}\label{sec:low}

Here we check positivity \emph{after} mixing. Write
$K=2^{30}$ and $z=K\rho-y^3$, so that $a=e(1+zy)$.
In this section the indices of matrices are $0,V,L,B,R$ in
that order. Write a test as $g(aV)=c^\T F$ on the nonpolar
alphabet. Thus $g(\sigma a)=c_0+\sigma c_V$ on the two ordinary
values. Let $E_i$ be the diagonal matrix with its only nonzero
entry a one at $ii$.

\subsection{Exact matrices}
Let $j\in\{1,2,3,4\}$ and put $i=0$ if $j$ is even, $i=V$
otherwise. Define
\[
       U_j(a)=\sum_{\sigma=\pm1}
                    \frac{1+\sigma a}{2}\,\sigma^j H_j(a,\sigma a,a).
\]
The contribution of the paired state before its probability
factor is
\begin{equation}\label{eq:pairedblock}
       N(N-2)\big[2(1-a^2)^j+(N-4)U_j(a)\big] E_i .
\end{equation}
Indeed, for any first satellite on a different line from the
anchor, there are two choices of the second satellite on the
first satellite's line. These give the first term after summing
signs. For the other $N-4$ choices the sign law
\eqref{eq:pairedsign} is invariant under reversing any line.
Only the indicated parity remains. Conditional on the opposite
edge being $a$, the product of the two incident signs has mean
$a$. The opposite sign gives the same answer by reversing a line.
This proves \eqref{eq:pairedblock}.

Set $\kappa=(1-4y^2)(1-2r)$. For the unpaired law put
\begin{align}
 R_j&=\kappa\,\E\big[FF^\T(1-a^2V^2)^j\big],\label{eq:repeat}\\
 D_j&=\kappa y^{-8}\E\big[F_1F_2^\T H_j(aV_1,aV_2,aV_3)\big].
                                                     \label{eq:distinct}
\end{align}
The first expectation is over a single edge, the second over
the distinct triangle. Multiply the full matrix by
$\kappa/(\rho N(N-1))$. It becomes
\begin{equation}\label{eq:sum}
 R_j+(1+\rho-2y^8)D_j
 +\kappa\,\frac{(1-\rho)(N-2)}{\rho(N-1)}
               \big[2(1-a^2)^j+(N-4)U_j(a)\big]E_i .
\end{equation}
In particular every block in this sum uses the same $c_0,c_V$.

\subsection{Scaling the unpaired part}

For each $j$ let $S_j$ be the diagonal matrix with entries
$y^{-p_i/2}$, using the corresponding row of the following table.
\begin{equation}\label{eq:scales}
\begin{array}{c|rrrrr}
  j&0&V&L&B&R\\\hline
  1&-5&-4&-3&-3&2\\
  2&-3&-1&-1&-1&4\\
  3&-1&0&1&1&4\\
  4&0&0&1&1&4
\end{array}
\end{equation}
Introduce a matrix supported on the first four indices, given
there by
\begin{equation}\label{eq:meanblock}
 M=\begin{pmatrix}
 1&1/2&64&1\\
 1/2&4096&0&0\\
 64&0&8192&64\\
 1&0&64&2
 \end{pmatrix}.
\end{equation}
It is the two-edge moment matrix of $(1,V/y,L/y,B/y)$.
Its Schur complement at the first index is
$1-1/16384-2/3$, so $M\succeq E_0/4$.

\begin{lemma}\label{lem:table}
For bounded $z$, the matrices $S_j R_j S_j$ and $S_j D_j S_j$
have the following entries up to an additive $O(\sqrt y)$ in
each position. For the second distinct matrix add $2zM$ to
the displayed entries. The diagonal entries are
\begin{equation}\label{eq:diagtable}
\begin{array}{c|rrrrr}
  &0&V&L&B&R\\\hline
 R_1&0&0&0&0&0\\
 D_1&1/2&1&1/16&1/16&32768\\[1pt]
 R_2&0&0&0&0&128\\
 D_2&-45&31&3/16&45/256&499712\\[1pt]
 R_3&0&1&64&1&128\\
 D_3&1&4&-1/2&-253/512&0\\[1pt]
 R_4&1&1&64&1&128\\
 D_4&6&0&0&0&0
\end{array}
\end{equation}
Apart from symmetry the only off-diagonal entries, before
adding $2zM$, are
\begin{equation}\label{eq:offtable}
 \begin{array}{c|rrrrr}
 &0L&0B&VL&VB&LB\\\hline
 D_2&-5952&-42&-3/64&3/16&0\\
 D_3&0&0&0&0&-9/128
 \end{array}
\end{equation}
\end{lemma}

\begin{proof}
We give the coefficient calculation. Multiplication by $V$ takes
the column $F$ to $PF$, where
\[
 P=\begin{pmatrix}
 0&1&0&0&0\\
 1&0&-3/4&3&A^2-1\\
 0&0&-1/2&0&0\\
 0&0&0&-2&0\\
 0&0&0&0&-A
 \end{pmatrix}.
\]
Put $J=I-a^2P^2$, $G=\E FF^\T$ and $T_i=\E[F_1F_2^\T F_{3,i}]$.
For $G$ use the first two rows $\E F^\T$ and $\E VF^\T$ and
the diagonal block $\diag(f,g,w)$ on the last three indices.
All $T_i$ are given by \eqref{eq:moments}, with a constant
index omitted and the empty entry equal to one. Thus
$R_j=\kappa J^j G$. Put
\[
      M_\ell=\sum_{i}(P^\ell)_{0i}T_i .
\]
For $b=v-tu$ and $U$ from \eqref{eq:kernel}, the matrix of a
monomial $b^\ell U^h$ in the distinct expectation is
\begin{equation}\label{eq:coefficient}
 C_{\ell h}=a^\ell\sum_{s=0}^\ell\binom{\ell}{s}(-a)^s
      (J^hP^s)M_{\ell-s}(J^hP^s)^\T .
\end{equation}
Indeed $M_\ell$ inserts $V_3^\ell$ in that expectation, and the
binomial theorem applies to $b=a(V_3-aV_1V_2)$.

For completeness the full prescription for $D_j$ is to take the
following rows in order and multiply by $(1-4y^2)y^{-8}$:
\begin{equation}\label{eq:rows}
\begin{aligned}
 &(1-2r)C_{10},\\
 &(1-r)C_{20}-r C_{01},\\
 &(1+r)C_{30}-3r C_{11},\\
 &(1+r)(1+3r)C_{40}-6r(1+r)C_{21}+3r^2 C_{02}.
\end{aligned}
\end{equation}
These are the zonal polynomials multiplied by $1-2r$.
The factor $1-4y^2$ clears the two denominators in the moment
table, leaving Laurent polynomials in $y$, with polynomial
coefficients in $z$.

Here are details for extracting the entries. In the $i,i'$ position
of $\kappa J^j G$ and of the indicated multiple of
\eqref{eq:rows}, retain the terms of degree at most $(p_i+p_{i'})/2$
in $y$. Multiplication gives zero below this degree and at this
degree gives \eqref{eq:diagtable}--\eqref{eq:offtable} with the
stated $2zM$ addition. In particular
\[
 \E V^2=1-45y+O(y^2),\qquad
 \E (V^3-3V)=y+O(y^3),\qquad \E V^4=9+O(y).
\]
These give the first constant-index terms at orders two, three and
four. At order two the term $2zM$ comes from $a^2-r$ in the
coefficient of the two-edge moment. For example the additional
$0L$ entry is the coefficient of $y^2$ in
\[
              -\tfrac34 LL+3LB+(A^2-1)LR,
\]
namely $-5952$. At order one a potentially larger $VR$ entry
cancels since
\[
 \E[V_1R_2(V_3-aV_1V_2)]
       =-yw/2+aA\,\E[V_1^2 R_2]=O(y^2w).
\]
The finite calculation can also be verified entry by entry with
the following loop, where $[y^\ell]$ takes a coefficient in
$\mathbb Q[z]$ and the input matrices are unscaled:
\begin{quote}\small
For $j=1,2,3,4$, for $W=R_j,D_j$, for $0\le i\le i'\le4$,
start the output at zero. For each power $\ell$ in $W_{ii'}$,
discard it if $2\ell>p_i+p_{i'}$, check $[y^\ell]W_{ii'}=0$
if $2\ell<p_i+p_{i'}$, and otherwise record $[y^\ell]W_{ii'}$.
\end{quote}
The remaining exponents after scaling are at least $1/2$.
This proves the uniform error claim.
\end{proof}

\subsection{The paired correction}

Put $q=r/\rho$, so $0<q\le1/2$. Under the same congruence the
last summand in \eqref{eq:sum} is, up to $o(1)$ uniformly,
\begin{equation}\label{eq:pairedlimit}
 (1-\rho)\times
 \begin{cases}
       2q E_V & (j=1),\\
       2K(1+\rho) E_0 & (j=2),\\
       (-2-2q)E_V & (j=3),\\
       (-2+2q)E_0 & (j=4).
 \end{cases}
\end{equation}
To verify this, write $x=a^2$. Averaging the two signs gives
\begin{align*}
 U_1&=0,\qquad (1-2r)U_2=(1-x)(x-r),\\
 (1-2r)U_3&=-2(1+r)x^2(1-x),\\
 (1-2r)U_4&=(1+r)(1+3r)x^2(1+2x-3x^2)\\
 &\hspace{21mm}{}-6r(1+r)x(1-x)^3+3r^2(1-x)^4.
\end{align*}
For the second order use
\[
           x-r=-2r^2+2Kr\rho y+O(r^3+r\rho^2y^2).
\]
The factor $y^3/\rho$ from the scaling and
\eqref{eq:sum} multiplies a bracket whose first two constant terms
are $2-2(1+\rho)$. Their sum gives $-2y^3$, which vanishes.
The errors cost $O(y^3r/\rho+\rho y)$, since $N=(1+\rho)/r^2$.
For the third and fourth orders, at $a=e(1-r)$ one has
\[
       U_3=-2r^2+4r^3+O(r^4),\qquad
       U_4=-2r^2+10r^3+O(r^4).
\]
Changing $a$ to \eqref{eq:params} costs $O(r^2\rho y)$ in each.
The repeated terms start at $2-6r$ and $2-8r$ respectively,
giving \eqref{eq:pairedlimit} after division by $\rho$.
The first order follows immediately.

\begin{proof}[Proof of Theorem~\ref{th:family}]
In \eqref{eq:sum} after scaling, take the displayed matrices of
Lemma~\ref{lem:table}, put $z=K\rho$, multiply the distinct ones
by $1+\rho$ and add \eqref{eq:pairedlimit}. This changes each
entry by $o(1)$ uniformly. We check that the resulting four
matrices are positive definite for the whole compact rectangle
$0\le\rho\le1$, $0\le q\le1/2$.

At order one this is immediate. At order two, on the first four
indices the result dominates
\[
       (1+\rho)\big[D_2^{\,0}+(K/2)E_0\big],
\]
where $D_2^{\,0}$ is the displayed constant matrix at $z=0$.
Indeed $M\succeq E_0/4$ and $1-\rho+\rho/4\ge1/4$.
On normalizing this lower bound to unit diagonal, the absolute
entries at $0L,0B,VL,VB$ are less than
$0.594,0.005,0.020,0.081$, respectively.
Strict diagonal dominance follows. The last entry is positive
and has no cross terms.

At order three the $V$ diagonal is at least $2$. The $L,B$
diagonals are at least $63,6/512$, with cross entry of magnitude
at most $18/128$. This block and the two remaining scalar entries
are positive definite. At order four the first diagonal is at
least $5$ and the rest are positive. Compactness now absorbs
the uniform errors. Together with Section~\ref{sec:positive}
this proves all the requirements.
\end{proof}

Taking $\rho=2^{-30}y^3$ in Theorem~\ref{th:family} gives $a=e$
and the first inequality of \eqref{eq:main}. Taking
$\rho=(2d+k)/d^2$ gives the right inequality of \eqref{eq:window}.
Both choices lie in the allowed range for all sufficiently large
$d$. This completes the asymptotic claims in
Theorems~\ref{th:gap} and~\ref{th:window}.

\section{A rational example}\label{sec:example}

We now prove the finite assertion in Theorem~\ref{th:gap}.
This proof is independent of how soon the asymptotic estimates
take effect. Set
\[
   d=4^{64},\quad y=2^{-32},\quad \rho=3/d,\quad
   N=d(d+3),\qquad a=e(1-1/(4d)).
\]
These satisfy \eqref{eq:params}. We give the verification in
detail, with two short exact implementations in the supplement.
The first uses elimination, and the second uses determinants
expanded by permutations. Only rational arithmetic is required.

\begin{proof}[Proof of the finite bound]
Use the ordered angle list
\[
                 \mathcal I=(a,-a,-a/2,-2a,-aA,-1,1).
\]
For the first five entries form $p_{ijk}$ using
\eqref{eq:invert} and \eqref{eq:moments}: substitute three indicators,
expand and replace each product by its moment. Sum over the last
index to obtain $p_{ij}$, then over the last two to obtain $p_i$.
The entries $p_{ijk}$ are nonnegative, sum to one and give all
$p_i>0$. Form the two arrays of Section~\ref{sec:construction}
in the seven-angle list, filling missing entries with zero, then
take their mixture $\lambda_{ijk}$. For each array, checking the
$7^3$ entries gives nonnegative masses on the Gram domain,
permutation symmetry and the marginal identities
$\sum_{j,k}\lambda_{ijk}=N\lambda_{i i\,7}$, with corner $N$ and
total $N^3$. Angles are numbered starting at one here.

For order zero form $C_{ij}=\sum_k\lambda_{ijk}$. We have
$C(\one-N e_7)=0$, where $e_7$ selects the last coordinate.
Delete the last row and column. For the positive orders use
\[
          C^{(h)}_{ij}=\sum_k\lambda_{ijk}
                     H_h(\mathcal I_i,\mathcal I_j,\mathcal I_k)
                       \qquad (1\le i,j\le5).
\]
The missing incident rows and columns are zero.
The recurrence starts at $1,b$ and continues by
\[
       H_h=\frac{(d+2h-5)bH_{h-1}-(h-1)U H_{h-2}}{d+h-4}.
\]
Here are the sign checks on the leading principal minors.
\begin{center}
\begin{tabular}{@{}lccccc@{}}
\toprule
Order & $0$ reduced & $1$ & $2$ & $3$ & $4$\\
\midrule
Positive & $6/6$ & $5/5$ & $5/5$ & $5/5$ & $5/5$\\
\bottomrule
\end{tabular}
\end{center}
For example, to reproduce a column clear one common positive
denominator. With the first entry $c$ and remaining first column
$u$, verify $c>0$, replace the array by $c$ times its trailing
block minus $uu^\T$, and continue to the empty array. Each step
takes a positive multiple of a Schur complement.

For $h\ge5$ use the proof in Section~\ref{sec:positive}. The
sixth moment of $Y$ there is $15/[(d-2)d(d+2)]\le64y^{12}$,
so $\E |Y|^5\le64y^{10}$. Each nonpolar angle is at most $y$
in magnitude and those other than $-aA$ have magnitude at most
$2y^2$. On distinct unpaired labels the projected cosine therefore
has magnitude at most $6y^2$, or $4y$ if the opposite value
is $-aA$. On distinct paired lines only the first estimate is
needed. By $(u+v)^5\le16(u^5+v^5)$ for $u,v\ge0$ the required
relative bound in both cases is at most
\begin{equation}\label{eq:tail}
 16N\left[(6^5+64)y^{10}+(4y)^5\max_i\frac{p_{iR}}{p_i}\right]
                    <\frac1{128}.
\end{equation}
The final comparison is rational, with $i$ ranging over the first
five values. This proves positivity in every order and hence the
claimed bound by Lemma~\ref{lem:bridge}.
\end{proof}

\section{Consistent distributions on sets of labels}\label{sec:local}

The obstruction is stable under additional local tests. We give
an elementary extension with an explicit cutoff for the finite
example. We distinguish carefully between two requirements.
One concerns true joint distributions on small subsets. The other
tests sums over the whole label set but uses marginals of order
at most three.

\begin{theorem}\label{th:local}
For integral $N$ in Theorem~\ref{th:family} and $b_0=\lfloor
c d^{1/4}\rfloor$, with an absolute $c>0$, the following hold.
They also hold in Section~\ref{sec:example} with $b_0=2^{17}$.
\begin{enumerate}
\item For every subset of at most $b_0$ labels from $[N]$ there
is a distribution of unit vectors in $\R^d$ with inner products
at most $a$ between distinct labels. The laws are exchangeable
and agree on overlaps. Their first three marginals realize the law
of Sections~\ref{sec:construction}--\ref{sec:low}, with uniform
rotation and the convention that repeated labels are copied.
\item Given any one label and its entire vector, the conditional
variance of a sum of separate tests of the other vectors is
nonnegative. Each test may depend on the label and the exposed
vector. Require square integrability for the conditional law of
each tested vector given the anchor. For the unconditional
version use the joint law of the anchor and the tested vector.
\end{enumerate}
\end{theorem}

In the second assertion a variance is evaluated by expanding a
square and using the available marginal distributions term by
term. No joint distribution on all $N$ points is assumed.

\subsection{Extending nearly independent sign triples}

\begin{lemma}\label{lem:edge}
Let the edges of a complete graph on $b\ge3$ vertices have finite
alphabets, each with two ordinary signs and possibly exceptional
values. Suppose each triangle is given a probability table on
its three edges and the individual edge marginals agree. Assume
the following estimates with uniform constants as $y\to0$.
\begin{enumerate}
\item The probability of an exception on any edge is $O(y)$.
\item Given any specified exceptional value of positive probability
on one edge, in each triangle containing it the probability of
another exception is $O(y)$. Each particular pair of ordinary
signs on the remaining edges has conditional probability
$1/4+O(y)$.
\item Each all-ordinary triple of signs has probability $1/8+O(y)$.
\end{enumerate}
Then for sufficiently small $by$, depending only on these
constants, there is a common distribution on the whole graph
with precisely these triangle laws.
\end{lemma}

\begin{proof}
We construct a mixture in three parts of respective weights
$1/4,1/4,1/2$. Masses assigned toward the prescribed tables
include those weights.

\smallskip
\noindent\emph{Part A.}
Randomly order the vertices, group them into disjoint triples and
leave fewer than three vertices over. A specified triangle is
selected with probability
$p=\lfloor b/3\rfloor/\binom b3\ge b^{-2}$.
On each selected triangle give each outcome with at least two
exceptions probability $4/p$ times its target. Their total
probability is $O(b^2y^2)$, so this is possible. Use independent
choices and, in the remaining probability, leave the three edges
unassigned. Fill all unassigned edges independently with fair signs.
Any triangle with at least two exceptional edges must have been
selected, since the two edges meet at a vertex. Thus all the
prescribed masses for these outcomes are attained exactly.

Fix now an exceptional value on an edge $E$ with marginal
$\pi>0$. Let $\delta_T$ denote the conditional probability of
another exception in triangle $T$ given this value on $E$.
Part A uses the fraction $\alpha=\sum_{T\supset E}\delta_T=O(by)$
of $\pi$. In a given $T$ the mass taken from each of the four
ordinary pairs accompanying the value is
$\pi(\alpha-\delta_T)/4$. Indeed in those outcomes the selected
triple using $E$ has its third vertex outside $T$ and both
remaining signs of $T$ are free.

\smallskip
\noindent\emph{Part B.}
The residual marginal for the value is $\pi'=(1-\alpha)\pi$.
The four residual masses in $T$ just described, divided by
$\pi'$, are a distribution $D_T$ with entries $1/4+O(y)$.
Here the error is uniform because the subtracted part was uniform
on these four outcomes and $\alpha\le1/2$.

Use a fresh random ordering to select disjoint pairs, with
at most one leftover vertex. Each edge is selected with
probability $p'\ge1/b$. On each selected edge independently
assign each exceptional value with probability $4\pi'/p'$,
leaving the rest unassigned. The total is $O(by)$ at any
selected edge. The edges with exceptions now form a matching.
Given the specified value on $E$, let $\gamma_T$ be the probability
that the third vertex of $T$ belongs to another edge of this
matching. By independence given the grouping, $\gamma_T=O(by)$.

If the third vertex is outside the matching, request the two
remaining signs of $T$ jointly with distribution
\[
      \frac{D_T-\gamma_T\,\mathrm{Unif}_4}{1-\gamma_T},
\]
whose entries are $1/4+O(y)$. The requests are disjoint as sets of
edges. Each requested edge has one endpoint in a unique matched
edge and the other outside the matching. Satisfy the requests
independently and fill all free edges with independent fair signs.
When the third vertex is also matched, both signs are free.
Averaging gives $D_T$ exactly, as required. This exhausts every
outcome having an exception.

\smallskip
\noindent\emph{Part C.}
The remaining mass in every triangle is $1/2$. After normalization
its table $P_T$ still has consistent edge marginals. Its entries
are $1/8+O(y)$. In fact in A any fixed edge lies in a triple with
an assignment with probability $O(by^2)=O(y)$, by summing over
third vertices. In B a triangle has an exception with probability
$O(y)$, and conditional on the matching and exceptional choices
leaving it ordinary, it receives at most one edge from each request.
Thus its three signs are independent with biases $O(y)$ under
this conditioning. These estimates justify the entry claim.

Write $Q_T$ for the product of the three single-edge marginals
of $P_T$. Greedily color all triangles so that triangles sharing
an edge have different colors. At most $m=3(b-3)+1$ colors suffice.
Choose a uniform color from these $m$, allowing empty classes.
Independently on each selected triangle use the distribution
\[
                          Q_T+m(P_T-Q_T).
\]
This is nonnegative since $Q_T$ has entries bounded below and
$m(P_T-Q_T)=O(by)$. It preserves every edge marginal. Fill the
remaining edges independently from their marginals. An unselected
triangle meets each selected one in at most one edge and hence
has product law $Q_T$. Averaging gives $P_T$, as desired.
\end{proof}

\subsection{The cutoff in the finite case}

Lemma~\ref{lem:prob} and the exceptional pair ratios show that
the hypotheses of Lemma~\ref{lem:edge} hold in the unpaired state.
On distinct lines in the paired state, \eqref{eq:pairedsign}
satisfies them with no exceptions. In that state we may reverse
the incident signs at each vertex independently and fairly
after the construction, since this preserves its triangle targets.

We record the actual bounds used in Section~\ref{sec:example}.
At $y=2^{-32}$ the following constants multiplying $y$ suffice
by the rational checks in the supplement:
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Single-edge probability of an exception&66\\
Probability of a further exception given one exceptional value&338\\
Error from $1/4$ for a particular ordinary pair given that value&128\\
Error from $1/8$ for a particular all-ordinary triple&38\\
\bottomrule
\end{tabular}
\end{center}
For $b\le2^{17}$ we have $by\le2^{-15}$. In A the assignment
probability given selection is bounded by
$12b^2\cdot66\cdot338y^2<0.001$, and $\alpha\le338by<0.011$.
A fixed edge is in an assigned triple with probability at most
$12b\cdot66\cdot338y^2<8.2y$ in this part. Thus each all-ordinary
entry differs from $1/8$ by at most $25y$ per unit mass in A.

In B each assignment probability given pair selection and
each $\gamma_T$ are at most $264by<0.009$. The entries of $D_T$
differ from $1/4$ by at most $(128+338/4)y/(1-0.011)<216y$.
The requested pair entries have errors below $219y$, and their
single signs have errors below $438y$. Conditional on the
exceptional assignments leaving a particular triangle ordinary,
the product error is bounded by $3\cdot0.251\cdot438y<330y$
by telescoping. The event of an exception on that triangle costs
at most $3\cdot264y/8$ more in comparison with $1/8$. The total
error is less than $430y$ per unit mass in B.

In C it follows that $P_T$ has entry errors at most
$[2\cdot38+(25+430)/2]y<304y$. Its one-edge errors are at most
$1216y$ and the product $Q_T$ has entry errors at most
$3\cdot0.251\cdot1216y<917y$. In particular every entry is
above $0.124$, while the correction is bounded by $3663by<0.112$.
This proves the stated cutoff for the edge distributions.

\subsection{From edges to unit vectors}

\begin{proof}[Proof of Theorem~\ref{th:local}, first assertion]
Sample at the top size $b_0$ and choose the state with its original
probability. In the unpaired case each slot starts a new line.
For the paired case we describe a rule that also works for odd $N$.
When $u$ lines have appeared, give weight $N-2u$ to a new line
and weight one to each unused partner of a singleton line.
Normalize by $N$ minus the number of slots already drawn.
These weights are nonnegative in the range of the theorem.
Each specified matching pattern on $j$ slots with $u$ lines
has probability
\[
         \frac{\prod_{i=0}^{u-1}(N-2i)}
                    {\prod_{i=0}^{j-1}(N-i)} .
\]
It is exchangeable, and restriction to three slots gives the
paired multiplicities of Section~\ref{sec:construction}.

Apply the edge construction on the resulting $b$ distinct lines,
using the prescribed lower marginals if $b<3$.
Every absolute cross inner product is at most $y$ in the finite
case and for sufficiently large $d$ uniformly in
\eqref{eq:params}. Since $(b-1)y<1$, the resulting Gram matrix
is positive definite. As $b\le d$ we can take unit vectors with
this Gram matrix. Restore partners at opposite orientations.
Take a uniform simultaneous rotation and permute the top slots
uniformly. Conditional on any subtuple's Gram matrix, its law
is uniform on the corresponding orbit, since the orthogonal
group acts transitively even when there are partners.
For a fixed matching pattern the construction gives the prescribed
conditional sign laws, reversing signs at partners. Averaging over
the patterns with the displayed probabilities gives the required
two- and three-slot marginals.
For every smaller label set take the marginal of this one
exchangeable top distribution. This ensures consistency without
requiring independent constructions at different sizes to agree.
\end{proof}

\subsection{Sums over all labels}

\begin{proof}[Proof of Theorem~\ref{th:local}, second assertion]
Condition on the first vector $x$. The angular data are unchanged
since the anchor is uniform given every Gram matrix. First take
one common test $f$ of a satellite and include a deterministic
value for the anchor. The expected square of the sum, expanded
over all ordered pairs of labels, is nonnegative. To see this,
expand $f$ on each nonpolar latitude in harmonics on the unit
sphere in $x^\perp$. Averaging a product under the common rotations
fixing $x$ pairs equal harmonics and yields the zonal polynomial
in \eqref{eq:kernel}. Divide each radial coefficient by
$(1-t^2)^{j/2}$ at nonpolar values to obtain exactly the tests
in \eqref{eq:PSD}, up to the common factor $1/N$ for a specified
anchor. At a pole only the constant harmonic occurs.
Interpolation handles arbitrary radial coefficients, and finite
expansions suffice by $L^2$ approximation and Cauchy--Schwarz on
each pair distribution.

Subtract from every slot the same constant, the conditional mean
of the entire sum including the anchor divided by $N$. This gives
the variance of the sum over the remaining $s'=N-1$ slots, since
the anchor is deterministic. Write $D,B$ for the covariance form
at one satellite and the cross covariance form at two different
satellites respectively. We have proved $D+(s'-1)B\succeq0$.
Also $D-B\succeq0$ by half the expected squared difference on
one genuine pair. For separate tests $f_i$ with average $\bar f$
the required variance is therefore
\[
   s'\big(D+(s'-1)B\big)(\bar f,\bar f)
            +\sum_i(D-B)(f_i-\bar f,f_i-\bar f)\ge0.
\]
The unconditional assertion follows by adding the variance of
the conditional mean after averaging over the anchor.
\end{proof}

The argument allows polarization and nonnegative reweighting
of the anchor. One may also mark distinct slots independently
given their vectors, using label-dependent probability kernels
and copying the mark on a repeated label. Require square
integrability under the resulting laws. Averaging each test
over its mark preserves cross terms. Restoring the diagonal
adds nonnegative conditional variances.

\begin{remark}\label{rem:twoanchors}
Exposing the state is a different operation. At a paired anchor
the order-three test with $g(\sigma a)=\sigma$ would require,
by \eqref{eq:pairedblock},
\[
               N-4\ \le\ \frac{(1-a^2)^2}{a^4}\frac{d-2}{d+1}.
\]
Since $a\ge e(1-r)$, the right hand side is at most
$d^2(1-r+O(r^2))$, too small. The strict violation in the
finite example is also checked in the supplement.
If the paired state has positive mass, two fixed labels are
opposite with positive probability. This event reveals the state
and leaves the first pole uniform. By the sampling rule above,
two further distinct labels are then partners with probability
$1/(N-3)$, and the three-line sign law is unchanged.
The two exposed poles contribute zero. Thus positivity can fail
after two labels are exposed. The supplement
\texttt{LOCAL\_EXTENSION.md} gives a scalar test and treats
separately the constructions with at most one matched pair.
Theorem~\ref{th:local} does not assert feasibility in a higher-point semidefinite
hierarchy.
\end{remark}

\appendix
\section{A comparison with two-point bounds}\label{sec:two}

Write $\B_2(d,s)$ for the ordinary Delsarte bound, the infimum of
$F(1)/F_0$ over polynomials nonpositive on $[-1,s]$ with
nonnegative spherical coefficients and constant coefficient
$F_0>0$. A positive measure of mass $N$ with unit mass at one,
the remaining mass on $[-1,s]$, and nonnegative zonal sums at
every degree, implies $\B_2(d,s)\ge N$ by integration.

\begin{proposition}\label{prop:two}
For sufficiently large $d$,
\[
           \B_2(d,e)=d^2+\tfrac12d^{3/2}+\tfrac32d .
\]
Moreover $\B_2(d,s)/d^2\to\infty$ whenever $d(s-e)\to+\infty$.
\end{proposition}

\begin{proof}
For the first assertion we spell out the Levenshtein quadrature
and its higher-degree tests in this specialization
\cite{BDB,BDHSS,BDHSS2}. Let $\mathcal E$ be integration in
the uniform spherical coordinate measure in dimension $d$. Put
\[
 c=\frac{e(1-e)}{1+2e^2},\qquad
 q(t)=(t-e)(t^2+t+c),\qquad
 F(t)=(t-e)(t^2+t+c)^2 .
\]
Let $u>v$ be the two roots of $t^2+t+c$. Using
$\mathcal E(t^2)=e^2$ and $\mathcal E(t^4)=3e^4/(1+2e^2)$
one gets $\mathcal E((1-t)q)=\mathcal E(t(1-t)q)=0$.
Consequently interpolation on $1,e,u,v$ is exact under
$\mathcal E$ through degree five, by division by $(1-t)q(t)$.
Scale all the weights by
\[
             N=\frac{q(1)}{\mathcal E q}
                           =\frac{2+e+3e^2}{2e^4}
\]
to give mass one at one. We have
\[
 u=-e+2e^3+2e^4+O(e^5),\qquad v=-1-u,
\]
and the new weight at $v$ is
\[
 r_v=N\frac{e^2(1+e+u)+eu}{(1-v)(v-e)(v-u)}
                      =1+5e+O(e^2).
\]
Here the numerator inside the fraction is
$\mathcal E((1-t)(t-e)(t-u))=2e^4+4e^5+O(e^6)$.
The remaining two weights are both $(1/2+o(1))N$ by the constant
and linear equations. In particular all weights are positive.

Positive degrees through five have zero zonal sum.
For $j\ge6$ use \eqref{eq:laplace} with $h=6$ in dimension $d$.
At $e,u$ it gives $O(e^6)$, and at $v$ the first inequality
there gives $1-6e+O(e^2)$ as an upper bound on the modulus.
Thus the zonal sum is at least
\[
             1-r_v(1-6e+O(e^2))-O(Ne^6)=e+O(e^2)>0 .
\]
This proves the lower estimate uniformly in the degree.
For the other direction $F$ has the required sign and constant
coefficient $F(1)/N$ by quadrature. Expansion in the monic zonal
basis gives coefficients at degrees five down to one
\[
          1,\quad 2+O(e),\quad 1+O(e),\quad
                          e+O(e^2),\quad 2e^2+O(e^3).
\]
For the last entry the linear monomial coefficient is
$c^2-2ec=-e^2+O(e^3)$ and the cubic contributes
$3/(d+2)$ times its coefficient $1+O(e)$. The fifth power
contributes only $O(e^4)$. Hence $F$ certifies $N$.

For the second assertion fix any $C>1$. Put
\[
             b=1/(4C),\qquad m=2C/b^4,\qquad
             s'=e+4/(bd),\qquad N=Cd^2 .
\]
Take weights $1,m$ at $1,-b$ respectively, and split the mass
$N-1-m$ between $-e,s'$ to make the first moment zero.
Both small-node weights are asymptotic to $N/2$.
At those nodes $t^2=(s'-e)t+s'e$, so the second moment exceeds
$N/d$ by $4C\sqrt d/b+O(1)$ and the third tends to
$1-mb^3+4C/b=1+2C/b$. These verify orders two and three.
The sum of the monic fourth polynomial
\[
                   t^4-\frac6{d+4}t^2+\frac3{(d+2)(d+4)}
\]
tends to $1+mb^4-2C=1$. Finally \eqref{eq:laplace} with $h=5$
bounds the moduli at $-e,s'$ by $O(d^{-5/2})$ and at $-b$ by
$b^5+o(1)$ for every $j\ge5$. All the remaining zonal sums are at
least $1-mb^5-o(1)=1/2-o(1)$. Thus $\B_2(d,s')\ge Cd^2$.
Eventually $s\ge s'$, and $C$ was arbitrary.
\end{proof}

\section{Reproduction guide}\label{sec:replay}

Run \texttt{python3 -E -s -B checks/run.py} in the source
directory with Python 3.10 or later and assertions enabled.
Only the standard library is needed.
\begin{itemize}
\item \texttt{poly.py} and \texttt{window.py} implement
\eqref{eq:coefficient}--\eqref{eq:rows} over the rationals.
The variable named \texttt{H} in that computation is $z$.
\texttt{tables.py} compares every coefficient at the indicated
scale with Lemma~\ref{lem:table} and excludes all lower powers.
It checks the diagonal dominance estimates. For
\eqref{eq:pairedlimit} it uses \texttt{H} anew as $\rho$
and replaces any $y^\ell/\rho$ by $q y^{\ell-4}$.
No truncation is used in forming the input polynomials.
As a cross-check, \texttt{scaled\_checks.py} evaluates both
expectations directly from the five-symbol table. All 200
polynomials agree. The Lean theorem \texttt{table\_estimate}
gives explicit error bounds for both signs of $z$.
\item \texttt{example.py} implements Section~\ref{sec:example}.
\texttt{independent.py} recovers the probabilities by first fixing
the patterns with the most exceptions and then inverting binary
sign moments on the remaining positions. It reconstructs the
counts conditional on one anchor, uses closed forms for
$H_1,\ldots,H_4$, computes determinants and checks the bounds in
Section~\ref{sec:local}. It then runs \texttt{example.py} and
compares the ordered counts, kernels and \eqref{eq:tail} exactly.
\item \texttt{margins.py} checks the quartic identities and
the numerical estimates in the finite extension argument.
\texttt{lean\_table.py} matches the seven angles and both weighted
tables to the integer data in \texttt{PackingData.lean}.
\item \texttt{witness.py} reads only \texttt{witness.json}.
The 44 records store one mass per permutation of a sorted triple,
with the mixing weights included. Unlisted triples have mass zero.
This check bypasses moment inversion. The full run also compares
the expanded records with the Lean data.
\end{itemize}
For a direct check of all $j\ge5$ in the last implementation,
write $T=z^2+(1-z^2)Y^2$ in \eqref{eq:laplace}. We use
\[
 |P_j^{(d-1)}(z)|\le \E T^{5/2}
                \le\sqrt{(\E T^2)(\E T^3)} .
\]
The square of the last bound is rational on every nonpolar cell.
Rounding the root up to a multiple of $2^{-384}$ and summing the
weighted bounds gives a relative loss below $10^{-8}$ in each
of the five unpaired rows and in the single paired coefficient
after sign reduction. See \texttt{CERTIFICATE.md} for the details.

The inequality \eqref{eq:laplace} controls infinitely many
degrees. The scripts check the rational inputs and the resulting
bound. The paper supplies the analytic estimates.

The Lean~4.36 theorem \texttt{Kerdock.Packing.finite\_results} includes
the explicit obstruction for both primal models and the reduced
polynomial bound, the matrix formulation, and the fixed-size law.
See \texttt{CLAIMS.md} for the statement map and
\texttt{proof-index.json} for the inspected targets and their source
digests.

The formal proof of \eqref{eq:main} and \eqref{eq:window} gives
a sufficient dimension. For $d\ge 2^{7680}$, the field
\texttt{effective} of \texttt{PackingResults} replaces $1-o(1)$
in \eqref{eq:window} by $1-10d^{-1/4}$ on the entire real interval
$0\le k\le d^2-2d$. The counterexample at $d=4^{64}$ uses its
own rational certificate and needs no such threshold.

For Theorem~\ref{th:local}, the Lean declaration
\texttt{local\_theorems} covers both assertions.
The explicit example permits $96\cdot2^{17}$ labels.
For $d\ge2^{7680}$ and integral $d(d+2)\le N\le2d^2$ the
cutoff $\lfloor d^{1/4}/338\rfloor$ suffices.
The supplement \texttt{LOCAL\_EXTENSION.md} explains the two
constructions. The scripts check the 25 finite mixing probabilities,
the 29 uniform templates and the ordered moment identities.
Only the marginals through order three enter the variance test.

For Lemma~\ref{lem:edge}, \texttt{edge\_extension} uses a
second construction. If $e$ bounds the four errors in the lemma,
$be\le1/512$ suffices. The explicit cutoff uses separate estimates.

The declaration \texttt{packing\_theorems} combines the geometric
and program bounds. At $d=4^{64}$ the true maximum at $1/\sqrt d$
is $d(d+2)$. For $(1-1/(4d))/\sqrt d\le t\le1/\sqrt d$, each of
the three program bounds at $t$, rounded down, still exceeds
this size by at least $d$.

\clearpage
\section*{Research assistance}
OpenAI Codex assisted in the mathematical research, certificate
design, programming, Lean formalization, literature searches,
drafting and verification. The independent implementations in the supplement
are computational cross-checks. The author is responsible for the mathematical claims.

\end{document}